\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The shield number of the stable marriage problem}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\file}[1]{\texttt{#1}}

\title{The shield number of the stable marriage problem}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
How unstable can a complete matching of $n$ men and $n$ women be made? The shield number $\sigma(n)$ is the largest
number such that every instance of the stable marriage problem of size $n$ has a complete matching with at least
$\sigma(n)$ blocking pairs. Ishida conjectured that $\sigma(n)=\lfloor(n-1)^2/4\rfloor$, with a cyclic instance as an
extremal example, and proved this for $n\le4$. That the cyclic instance has no matching with more blocking pairs is known
from two formal proofs of October 2026, and we derive it from an identity of Corteel for permutations. We prove the
lower bound, and so the conjecture, for all $n$. More exactly, for every instance and every $k$ with $0\le k\le n-1$ there
are a complete matching, a set of $k$ men and a set of $n-1-k$ women such that each of these men forms a blocking pair
with each of these women. The existence of such rectangles of blocking pairs was open for $n\ge5$. The sum $n-1$ of the
two sizes is best possible for every $k\ge1$. The proof takes half a page: the women choose one after the other the man whom
they like least among those who are left, and when one woman drops out, exactly one more man is left over. The matching is
found in $O(n^2)$ steps, which is linear in the length of the lists.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}

An \emph{instance} of the stable marriage problem of size $n$ consists of $n$ men and $n$ women. Every man ranks all women
and every woman ranks all men, each in a strict order. A \emph{complete matching} $\mu$ gives every man $m$ a partner
$\mu(m)$, so that every woman is the partner of exactly one man. A man $m$ and a woman $w$ form a \emph{blocking pair} of
$\mu$, or \emph{block} $\mu$, if $m$ prefers $w$ to $\mu(m)$ and $w$ prefers $m$ to her partner $\mu^{-1}(w)$. By the
theorem of Gale and Shapley \cite{GS} every instance has a complete matching without blocking pairs. Ishida \cite{Ishida}
asks for the opposite: how many blocking pairs can we have in every instance? For an instance $S$ let $\beta(S)$ be the
largest number of blocking pairs of a complete matching, and let
\[
  \sigma(n)=\min_S\beta(S),
\]
where $S$ runs through all instances of size $n$. This is the \emph{shield number}: a good shield is an instance in which
no complete matching has many blocking pairs.

In the \emph{cyclic instance} $C_n$ the men and the women are numbered $0,1,\dots,n-1$. Man $g$ ranks the women in the order
$g,g+1,\dots,g-1$, beginning with the one he likes best, and woman $h$ ranks the men in the order $h+1,h+2,\dots,h$, where
the numbers are taken modulo $n$. So the woman whom a man likes best is the one who likes him least. The following is
called the Shield-Core conjecture.

\begin{conjecture}[Ishida {\cite[Section 1.1]{Ishida}}]\label{conj:main}
For every $n\ge1$ we have $\sigma(n)=\beta(C_n)=\lfloor(n-1)^2/4\rfloor$.
\end{conjecture}

\subsection{What was known}

Ishida proved $\sigma(n)\ge\lceil n(n-2)/6\rceil$ by taking the average over all complete matchings
\cite[Theorem 3.2]{Ishida}. That this average is at least $n(n-2)/6$ in every instance is already contained in a paper of
Eriksson and H\"aggstr\"om from 2008 \cite[Section 4]{EH}. Ishida also found a complete matching of $C_n$ with
$\lfloor(n-1)^2/4\rfloor$ blocking pairs \cite[Theorem 5.3]{Ishida}. For $n\le4$ the two numbers agree, and Ishida
concludes that the conjecture is true there.

In this matching of $C_n$ the blocking pairs are exactly the pairs in $A\times B$ for a set $A$ of men and a set $B$ of
women. Two conditions of the kind of Hall's theorem describe for which sets $A$ and $B$ an instance has a complete matching
that is blocked by all pairs in such a rectangle, a \emph{blocking biclique} in \cite[Lemma 6.1]{Ishida}. For $n\le4$ every
instance has such sets with $|A|\,|B|\ge\lfloor(n-1)^2/4\rfloor$ \cite[Proposition 6.7]{Ishida}. For $n=4$ this was checked by
computer. Whether it is true for all $n$ was left open \cite[Section 8]{Ishida}.

The bound $\beta(C_n)\le\lfloor(n-1)^2/4\rfloor$ was also left open in \cite{Ishida}. Two projects that use the proof
assistant Lean proved it in October 2026, AFTD \cite{AFTD} on 2 October and the Omega Institute \cite{OI} on 3 and
4 October. Both say that the inequality $\sigma(n)\ge\beta(C_n)$ remains open. In \cite{OI} it is also noticed that the
blocking pairs of a matching of $C_n$ are the alignments of a permutation, which were studied by Williams \cite{Williams}
and Corteel \cite{Corteel}. In Section~\ref{sec:cyclic} we use this to derive the bound in a few lines.

\subsection{The results}

What was missing is the lower bound for arbitrary instances.

\begin{theorem}\label{thm:main}
Let an instance of size $n$, a woman $z$ and a number $k$ with $0\le k\le n-1$ be given. Then there are a complete matching
$\mu$, a set $A$ of $k$ men and a set $B$ of $n-1-k$ women such that all pairs in $A\times B$ block $\mu$. They can be chosen
so that $z$ is not in $B$ and is not the partner of a man in $A$.
\end{theorem}

By symmetry we can prescribe the man who is left over instead of $z$. For $k=\lfloor(n-1)/2\rfloor$ the set $A\times B$ has
$\lfloor(n-1)/2\rfloor\lceil(n-1)/2\rceil=\lfloor(n-1)^2/4\rfloor$ elements. So $\beta(S)\ge\lfloor(n-1)^2/4\rfloor$ for every
instance $S$ of size $n$, and together with the bound for $C_n$ we get the following result.

\begin{corollary}\label{cor:main}
Conjecture~\ref{conj:main} is true for every $n$.
\end{corollary}

In other words, about a quarter of all pairs can be made to block at the same time, whatever the lists are. The matching can be
found in $O(n^2)$ steps (Proposition~\ref{prop:steps}). The theorem also settles the question about blocking bicliques in
\cite[Section 8]{Ishida}: for all $n$ and $k$, every instance has sets $A$ and $B$ of sizes $k$ and $n-1-k$ that satisfy the
two conditions in \cite[Lemma 6.1]{Ishida}. The sum $n-1$ of the two sizes is best possible for every $k\ge1$
(Proposition~\ref{prop:shape}). Section~\ref{sec:remarks} shows that a stronger inequality, which is suggested by
\cite[Section 4]{Ishida}, is false for $n=5$, and looks at unequal numbers of men and women and at incomplete lists.

\section{The proof of the theorem}\label{sec:proof}

Let $M$ be the set of the men and $W$ the set of the women of an instance of size $n$, and let $z\in W$.

\subsection{Choosing from the bottom}

We fix an order of the $n-1$ women in $W\setminus\{z\}$. For a set $B\subseteq W\setminus\{z\}$ let the women of $B$ choose
one after the other, in the fixed order. Each of them takes the man whom she likes least among the men in $M$ who are still
there. Let $p_B(w)$ be the man whom $w$ takes, and let $L(B)$ be the set of the men who are left over at the end. So
$|L(B)|=n-|B|$.

\begin{lemma}\label{lem:round}
Let $B\subseteq W\setminus\{z\}$ and $w\in B$.
\begin{enumerate}
\item[(a)] The woman $w$ prefers every man in $L(B)$ to $p_B(w)$.
\item[(b)] The set $L(B\setminus\{w\})$ consists of the men in $L(B)$ and one more man.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The men in $L(B)$ were still there when $w$ chose, and she took the one whom she likes least.

(b) Compare the round in which all women of $B$ choose with the round without $w$. Until it is the turn of $w$, the same men
are there in both rounds. After her turn there is one more man in the second round, namely $x=p_B(w)$. This difference of
one man remains. To see this, let $y$ be a woman who chooses later, let $x$ be the additional man at that time, and let $a$
be the man whom $y$ takes in the first round. In the second round she can choose among the same men and $x$. So she takes
$a$ or $x$, and then the additional man is $x$ or $a$.
\end{proof}

\subsection{The construction}

Let $B_0=W\setminus\{z\}$. The set $L(B_0)$ has one element $m_0$. For $i=0,1,\dots,n-2$ let
\begin{itemize}
\item $w_{i+1}$ be the woman whom $m_i$ likes least among the women in $B_i$,
\item $B_{i+1}=B_i\setminus\{w_{i+1}\}$, and
\item $m_{i+1}$ be the man who is in $L(B_{i+1})$ but not in $L(B_i)$. By Lemma~\ref{lem:round}(b) there is exactly one.
\end{itemize}
Thus $|B_i|=n-1-i$ and $L(B_i)=\{m_0,m_1,\dots,m_i\}$ for $0\le i\le n-1$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $0\le k\le n-1$. We put
\[
  \mu(m_i)=w_{i+1}\ \text{ for }0\le i<k,\qquad \mu(m_k)=z,\qquad \mu(p_{B_k}(w))=w\ \text{ for }w\in B_k.
\]
The women $w_1,\dots,w_k$, the woman $z$ and the women in $B_k$ are all women, and the women in $B_k$ take all men except
$m_0,\dots,m_k$. So $\mu$ is a complete matching. Let $A=\{m_0,\dots,m_{k-1}\}$ and $B=B_k$. These sets have $k$ and
$n-1-k$ elements, $z$ is not in $B$, and her partner $m_k$ is not in $A$.

Let $m_i\in A$ and $w\in B$. Since $i<k$, the set $B$ is contained in $B_{i+1}=B_i\setminus\{w_{i+1}\}$. So $w$ is one of the
women in $B_i$ and different from $w_{i+1}$, whom $m_i$ likes least among them. Hence $m_i$ prefers $w$ to
$w_{i+1}=\mu(m_i)$. Moreover, $m_i$ is in $L(B)$. By Lemma~\ref{lem:round}(a) the woman $w$ prefers him to $p_B(w)$, who is
her partner. So $(m_i,w)$ blocks $\mu$.
\end{proof}

\begin{proposition}\label{prop:steps}
The matching in Theorem~\ref{thm:main} can be found in $O(n^2)$ steps. This is linear in the length $2n^2$ of the lists.
\end{proposition}

\begin{proof}
First write down the place of every man in the list of every woman. After these $n^2$ steps a woman can compare two men in
one step. In the round for $B_0$ every woman goes through her list from the end until she finds a man who is still there.
This takes at most $n$ steps for each woman.

When $w_{i+1}$ drops out, the round need not be repeated. By the proof of Lemma~\ref{lem:round}(b) we only have to follow the
additional man $x$. At first he is the man of $w_{i+1}$. We go through the women in $B_{i+1}$ who come after her. If such a
woman likes $x$ less than her man $a$, then she takes $x$, and $a$ is the additional man from now on. The last additional
man is $m_{i+1}$. This takes at most $n$ steps, and so does the search for $w_{i+2}$ in the list of $m_{i+1}$, from its end.
There are fewer than $n$ such changes.
\end{proof}

\subsection{An example}\label{sec:example}

Table~\ref{tab:example} shows an instance with the men $1,2,3,4,5$ and the women $a,b,c,d,e$. Let $z=e$, and let the other
women choose in alphabetical order.

\begin{table}[ht]
\centering
\begin{tabular}{cccc}
\toprule
man & his list & woman & her list\\
\midrule
$1$ & $b\;a\;e\;d\;c$ & $a$ & $3\;2\;5\;4\;1$\\
$2$ & $c\;b\;e\;d\;a$ & $b$ & $4\;3\;5\;2\;1$\\
$3$ & $d\;c\;e\;a\;b$ & $c$ & $1\;4\;5\;3\;2$\\
$4$ & $a\;e\;d\;c\;b$ & $d$ & $1\;5\;2\;4\;3$\\
$5$ & $e\;c\;a\;d\;b$ & $e$ & $1\;2\;4\;3\;5$\\
\bottomrule
\end{tabular}
\qquad
\begin{tabular}{clccc}
\toprule
$i$ & choices & $L(B_i)$ & $m_i$ & $w_{i+1}$\\
\midrule
$0$ & $1a\;\;2b\;\;3c\;\;4d$ & $5$ & $5$ & $b$\\
$1$ & $1a\;\;2c\;\;3d$ & $4,5$ & $4$ & $c$\\
$2$ & $1a\;\;3d$ & $2,4,5$ & $2$ & $a$\\
$3$ & $3d$ & $1,2,4,5$ & $1$ & $d$\\
$4$ & & $1,2,3,4,5$ & $3$ & \\
\bottomrule
\end{tabular}
\caption{Left: the lists, beginning with the person who is liked best. Right: the rounds of the construction.}
\label{tab:example}
\end{table}

In the first round $a$ takes $1$. Woman $b$ likes $1$ least, too, but he is gone, so she takes $2$. In the same way $c$ takes
$3$ and $d$ takes $4$. The man $m_0=5$ is left over. Among $a,b,c,d$ he likes $b$ least, so $w_1=b$ drops out. Now $2$ is
there when $c$ chooses, and then $3$ is there when $d$ chooses. This time $m_1=4$ is left over in addition to $5$. He likes
$b$ least, but she has dropped out, so $w_2=c$.

For $k=2$ we get the matching $5b,4c,2e,1a,3d$ with $A=\{5,4\}$ and $B=\{a,d\}$. Man $5$ prefers $a$ and $d$ to $b$, and man
$4$ prefers them to $c$. The women $a$ and $d$ have the men whom they like least. So the four pairs $5a$, $5d$, $4a$ and
$4d$ block, as the theorem promises. This matching has no other blocking pairs. The largest number for this instance is
$\beta(S)=7$.

\section{The cyclic instance}\label{sec:cyclic}

For $g,h\in\{0,1,\dots,n-1\}$ let $d(g,h)\in\{0,1,\dots,n-1\}$ be the remainder of $h-g$ modulo $n$. In $C_n$ man $g$ prefers
women $h$ with small $d(g,h)$, and woman $h$ prefers men $g$ with large $d(g,h)$. So the pair $(g,h)$ blocks a complete
matching $\mu$ of $C_n$ if and only if
\begin{equation}\label{eq:block}
  d(g',h)<d(g,h)<d(g,\mu(g)),\qquad\text{where }g'=\mu^{-1}(h),
\end{equation}
see \cite[Proposition 5.1]{Ishida}. We regard $\mu$ as a permutation of the numbers $0,1,\dots,n-1$. Two numbers $i<j$ form a
\emph{crossing} of $\mu$ if $i<j\le\mu(i)<\mu(j)$ or $\mu(i)<\mu(j)<i<j$.

\begin{proposition}\label{prop:cyclic}
Let $\mu$ be a complete matching of $C_n$, let $q$ be the number of men $g$ with $\mu(g)<g$, and let $c$ be the number of
crossings of $\mu$. Then $\mu$ has exactly $q(n-1-q)-c$ blocking pairs. In particular,
$\beta(C_n)\le\lfloor(n-1)^2/4\rfloor$.
\end{proposition}

The inequality is the result of \cite{AFTD} and \cite{OI}. Here is a derivation from the literature on permutations.

\begin{proof}
A man and his partner do not block. So let $g\ne g'$ be two men and $h=\mu(g')$. If $g\le\mu(g)$, then the right inequality in
\eqref{eq:block} says that $g\le h<\mu(g)$, and then the left one says that $g<g'\le h$. If $\mu(g)<g$, then the right
inequality says that $h\ge g$ or $h<\mu(g)$. For $h\ge g$ the left inequality again says that $g<g'\le h$. For $h<\mu(g)$ it
says that $g'\le h$ or $g<g'$. Hence the pair $(g,\mu(g'))$ blocks $\mu$ if and only if one of the following four statements is true:
\begin{align*}
  &g<g'\le\mu(g')<\mu(g),   &&\mu(g')<\mu(g)<g<g',\\
  &\mu(g)<g<g'\le\mu(g'),   &&g'\le\mu(g')<\mu(g)<g .
\end{align*}
These are the cases in Corteel's definition of an alignment of the permutation $\mu$ \cite[Section 2]{Corteel}, so the
number of blocking pairs of $\mu$ is the number of its alignments. By \cite[Proposition 5]{Corteel} a permutation of $n$
numbers, $k$ of which satisfy $g\le\mu(g)$, has altogether $(k-1)(n-k)$ alignments and crossings. With $k=n-q$ this is the
first claim. The second one follows, because $q$ and $n-1-q$ are two integers with the sum $n-1$.
\end{proof}

With \cite[Theorem 5.3]{Ishida} or Theorem~\ref{thm:main} we get $\beta(C_n)=\lfloor(n-1)^2/4\rfloor$, and
Corollary~\ref{cor:main} is proved. The matchings of $C_n$ that reach this number are the permutations without crossings for
which $q$ is $(n-1)/2$, rounded up or down. For given $q=n-k$ there are $\frac1n\binom nk\binom n{k-1}$ permutations without
crossings, by a result of Williams \cite[Proposition 6.1]{Williams}.

\begin{proposition}\label{prop:shape}
Let $n\ge2$, let $A$ be a nonempty set of men and $B$ a nonempty set of women of $C_n$ with $|A|+|B|=n$. Then no complete
matching of $C_n$ is blocked by all pairs in $A\times B$.
\end{proposition}

\begin{proof}
Suppose that $\mu$ is such a matching. The partner of a man in $A$ is not in $B$, since the two do not form a blocking pair.
There are only $n-|B|=|A|$ women who are not in $B$. So all of them have partners in $A$, and every man who is not in $A$
has a partner in $B$. Choose a man $g\in A$ such that $g'=g-1$, taken modulo $n$, is not in $A$, and let $h=\mu(g')\in B$.
Since $(g,h)$ blocks $\mu$, we have $d(g',h)<d(g,h)<d(g,\mu(g))\le n-1$ by \eqref{eq:block}. But $d(g,h)<n-1$ implies
$d(g-1,h)=d(g,h)+1$. This is a contradiction.
\end{proof}

Hence, for $a,b\ge1$, every instance of size $n$ has a complete matching with a blocking rectangle of $a$ men and $b$ women
if and only if $a+b\le n-1$. For the same reason we cannot prescribe both persons who are left over in
Theorem~\ref{thm:main} if $1\le k\le n-2$. They are partners. If we add two persons to $C_{n-1}$ and could prescribe them,
the other pairs would form a complete matching of $C_{n-1}$ with a rectangle that Proposition~\ref{prop:shape} excludes.

\section{Remarks}\label{sec:remarks}

\begin{remark}\label{rem:benchmark}
Let $a(m,w)$ be the number of women whom $m$ likes less than $w$, and $b(m,w)$ the number of men whom $w$ likes less than
$m$. For an instance $S$ of size $n$ let $T(S)$ be the sum of all $n^2$ numbers $\min(a(m,w),b(m,w))$, divided by $n$. Ishida
proved $T(S)\ge\lfloor(n-1)^2/4\rfloor$, with equality for $C_n$ \cite[Corollary 4.2]{Ishida}, and left open whether every
instance has a random matching with at least $T(S)$ blocking pairs on average. This would imply $\beta(S)\ge T(S)$, which is
stronger than our lower bound. The inequality $\beta(S)\ge T(S)$ is true for all instances with $n\le4$, by a computer check
of all of them. For $n=5$ it is false. Let $S$ be given by the matrices
\[
  (a(m,w))=\begin{pmatrix}1&2&0&3&4\\1&0&4&2&3\\4&0&3&1&2\\3&1&2&4&0\\4&0&2&1&3\end{pmatrix},\qquad
  (b(m,w))=\begin{pmatrix}3&2&4&3&0\\4&3&0&2&1\\0&0&1&1&2\\2&1&3&0&4\\1&4&2&4&3\end{pmatrix}
\]
with a row for every man and a column for every woman. The sum of the $25$ minima is $26$, so $T(S)=26/5$. But none of the
$120$ complete matchings has more than $5$ blocking pairs. We found this instance by a computer search, and both programs in
Section~\ref{sec:programs} confirm it.
\end{remark}

\begin{remark}\label{rem:unequal}
Let there be $N$ men and only $n<N$ women. Everybody ranks the whole other side and prefers every partner to being alone, and
we consider the matchings in which all women have partners. We start the construction with the set of all women as $B_0$.
Then $N-n$ men are left over at the beginning, and in every step we can take for $m_i$ any man in $L(B_i)$ who has not been
used before. The men in $L(B_k)$ who have not been used stay alone, and all pairs in $L(B_k)\times B_k$ block. So for
$0\le t\le n$ there is a matching with a blocking rectangle of $N-t$ men and $t$ women. For $n\ge N/2$ this gives
$\lfloor N^2/4\rfloor$ blocking pairs. For $N\le8$ the largest of the numbers $t(N-t)$ with $0\le t\le n$ cannot be improved:
our second program shows that no matching has more blocking pairs if we take from $C_N$ all men, but only the women
$\lfloor iN/n\rfloor$ with $0\le i<n$.
\end{remark}

\begin{remark}\label{rem:incomplete}
Let $u$ of the $n^2$ pairs be unacceptable, because one of the two refuses the other. Only acceptable pairs can be matched and
can block, and everybody prefers an acceptable partner to being alone. Put the persons with whom somebody cannot be matched at
the end of the list, apply Theorem~\ref{thm:main}, and separate the unacceptable pairs of $\mu$. The acceptable pairs in
$A\times B$ still block. So there is a matching with at least $k(n-1-k)-u$ blocking pairs.
\end{remark}

\section{Programs}\label{sec:programs}

Two Python programs without shared code accompany this paper as ancillary files. They need no other packages and less than
a minute each. The first one, \file{verify.py}, compares the construction of Section~\ref{sec:proof} with the definition of a
blocking pair, for all instances with $n\le3$ and for $1808$ other instances with $n\le80$, always for all $k$, and counts the
steps. It goes through all complete matchings of $C_n$ for $n\le8$ and tests Remarks~\ref{rem:unequal}
and~\ref{rem:incomplete} on random instances. The second one, \file{second\_check.py}, does not use the construction. It
confirms Theorem~\ref{thm:main} for all $24^8=110{,}075{,}314{,}176$ instances with $n=4$. This is possible because the lists of
the men and the lists of the women can be treated separately, as in \cite[Proposition 6.7]{Ishida}. It compares $\beta(S)$
with $\lfloor(n-1)^2/4\rfloor$ and with $T(S)$ for all instances with $n\le4$, and it checks the identity in
Proposition~\ref{prop:cyclic} for $n\le7$ and the last statement of Remark~\ref{rem:unequal}. Both programs check the example
in Section~\ref{sec:example} and the instance in Remark~\ref{rem:benchmark}. The theorem, its corollary and the propositions do
not depend on any computation.

\section{Open questions}

Is $C_n$ for $n\ge4$ the only instance of size $n$ with $\beta(S)=\sigma(n)$, up to the names of the persons? The second
program shows this for $n=4$. For $n=3$ there are two others, up to the names and the exchange of men and women.

Is the bound in Remark~\ref{rem:unequal} best possible for all $N$ and $n$? What is the analogue of Theorem~\ref{thm:main}
for college admissions \cite{GS}, where a college has several places?

Can $\beta(S)$ be computed in polynomial time? Since $\beta(S)\le n(n-1)$, the matching in Theorem~\ref{thm:main} has at least
about a quarter of the largest possible number of blocking pairs.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}